\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,enumitem,booktabs}
\usepackage{xcolor}
\definecolor{links}{RGB}{22,59,109}
\usepackage[colorlinks=true,linkcolor=links,citecolor=links,urlcolor=links,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Susceptibility near the Bethe scale in the high-dimensional Edwards–Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin-glass susceptibility, high dimensions, self-avoiding walks, disorder chaos, Bethe approximation}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Var}{Var}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\av}[1]{\langle #1\rangle}

\DeclareMathOperator{\Cov}{Cov}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\versionline}{\small Version 1 \quad \href{https://doi.org/10.5281/zenodo.25911739}{doi.org/10.5281/zenodo.25911739}}
\allowdisplaybreaks[1]
\title{Susceptibility near the Bethe scale in the\\high-dimensional Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA\\
\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad
\href{https://orcid.org/0000-0002-6999-3691}{ORCID 0000-0002-6999-3691}}
\date{January 2027\\[3pt]\versionline}

\begin{document}
\maketitle
\begin{abstract}
We study the zero-field Edwards--Anderson model on $\Z^d$ with independent interaction strengths $\beta g_e/\sqrt{2d}$. For standard Gaussian bonds and $\beta=1+\lambda/d$ with fixed $\lambda<3/4$, the spin-glass susceptibility divided by $d$ tends to $2/(3-4\lambda)$, with volume taken to infinity first. At $\beta=1+3/(4d)$ the susceptibility has order $d^2$. We bound the correction to the inverse Bethe susceptibility on the scale $d^{-2}$ by testing a correlation row against signed products along simple paths. Below the endpoint we obtain the spatial distribution of squared correlations and the effect of resampling a fraction of order $1/d$ of the bonds. A second path estimate gives the leading susceptibility for symmetric unit-variance bonds, including fixed laws with infinite fourth moment.
\end{abstract}

\section{Introduction}

On a tree, the correlation between two spins in zero field with free boundary is the product of the edge correlations on the unique path between them. This makes it easy to count how much of a spin's influence reaches each successive generation. On a lattice several paths can end at the same spin. Their signs can disagree, and the normalization of the Gibbs law depends on the very bonds along which we try to propagate a correlation.

This paper asks how accurately tree counting describes the nearest-neighbor Edwards--Anderson model \cite{EA} when the dimension is large and the number of relevant generations diverges with it. For Gaussian bonds at the mean-field inverse temperature the tree calculation predicts susceptibility of order $d$. A shift of order $1/d$ can already make paths of length comparable to $d^2$ relevant. On this second scale even the shortest loops matter.

\subsection{Model and results}
Write $D=2d$. On the free box $G=\{1,\ldots,L\}^d$, the weight of $\sigma\in\{-1,1\}^G$ is proportional to
\[
 \exp\!\left(\sum_{e=xy}K_e\sigma_x\sigma_y\right),\qquad
 K_e=\frac{\beta g_e}{\sqrt D}.
\]
The sum runs over nearest-neighbor edges. The $g_e$ are independent copies of a symmetric random variable of second moment one. Write $\av{\cdot}_G$ for Gibbs expectation with fixed bonds and $\E$ for disorder expectation. Set
\[
 C^G_{xy}=\av{\sigma_x\sigma_y}_G,\qquad
 \chi=\chi_{d,L}=\frac{1}{|G|}\sum_{x,y\in G}\E[(C^G_{xy})^2].
\]
Thus $\chi$ is the expected squared Euclidean norm of a correlation row at a uniform site. It is also $|G|$ times the mean square of $|G|^{-1}\sum_x\sigma_x^1\sigma_x^2$ for two independent Gibbs samples at the same bonds. We use $\chi_d$ for its thermodynamic limit when it exists.

Put $t_e=\tanh K_e$, $m=\E t_e^2$ and $q=(D-1)m$. On the $D$-regular tree the total squared correlation in the free state, averaged over the bonds, is
\[
 U=1+Dm\sum_{n\ge1}q^{n-1}=\frac{1+m}{1-q},\qquad q<1.
\]
We call $q=1$ the Bethe scale. For Gaussian bonds and $\beta=1+\lambda/d$, the gap $1-q$ equals $(3-4\lambda)/D+O_\lambda(D^{-2})$. Thus the first-order prediction is singular at $\lambda=3/4$.

\begin{theorem}\label{thm:lead}
Suppose the $g_e$ are standard Gaussian. Fix $\lambda\le3/4$ and put $\beta=1+\lambda/d$. For all sufficiently large $d$, free and periodic boxes have the same finite limiting mean susceptibility. As $d\to\infty$,
\[
 \chi_d\sim\frac{2d}{3-4\lambda}\quad(\lambda<3/4),\qquad
 \chi_d=\Theta(d^2)\quad(\lambda=3/4).
\]
More generally, if $q\to1$ and $q\le1+(1-\eta)/D^2$ for fixed $0<\eta\le1$, then for some finite $K_\eta$,
\[
 1-o(1)\ \le\
 D^2\left(\frac1{\chi_d}-\frac{1-q}{1+m}\right)
 \ \le\ K_\eta+o(1).
\]
\end{theorem}

The bounds give the order of the correction. They leave its coefficient and the location of the spin-glass transition undetermined. Theorem~\ref{win:theorem} proves the estimates for both volume envelopes. Proposition~\ref{prop:volume} identifies the two envelopes. Together they prove Theorem~\ref{thm:lead}.

\subsection{The path bound and the reverse estimate}

In a finite loopless multigraph $H$ with independent symmetric interactions and zero field, Xu \cite[Corollary~2.2]{XuPath} proved
\begin{equation}\label{eq:xu}
 \E[(C^H_{xy})^2]\le M_H(x,y)
 :=\sum_{\gamma:x\to y}\prod_{e\in\gamma}\E\tanh^2 K_e .
\end{equation}
The sum runs over vertex-simple paths, with the trivial path for $x=y$. Parallel edges are distinguished. On a graph of maximum degree $D$ with common moment $m$, counting all nonbacktracking walks gives $\chi\le U$ for $q<1$. Lebedev \cite[Theorem~1.1]{Lebedev} obtained this Bethe bound directly. The issue here is how closely it can be approached.

To see the role of signs, fix a starting site $x$. For each endpoint $y$ add the products of $t_e$ along a selected family of simple paths from $x$ to $y$. Call the resulting vector $W$. Two distinct paths from $x$ have distinct edge sets, so their products are orthogonal in disorder mean. Consequently $\E\|W\|_2^2$ is exactly the path mass of the chosen family. The inequality
\[
 \E\|C^G_x\|_2^2\ge 2\E\langle W,C^G_x\rangle-\E\|W\|_2^2
\]
reduces the lower bound to a mixed inner product. A path expansion of the correlation matrix also appears in the high-temperature Sherrington--Kirkpatrick model in Brennecke, Schertzer, Xu and Yau \cite[Theorem~1.1]{BSXY}. The present geometry requires control of short returns and many successive deletions on paths whose lengths grow with $d$.

Fisher and Singh \cite[Sections~4--6]{FS} developed a large-dimensional expansion about the tree result. They identified the contribution of a square and the dependence on the fourth moment of the bonds. Their formal expansion goes beyond the order estimates here. In particular, the lower bound of one in Theorem~\ref{thm:lead} accounts for square exclusions alone. The work in Section~\ref{win:section} is to control the accumulated errors in a lower bound on $\chi$ uniformly through paths of length of order $D^2$.

\subsection{Consequences and extensions}

For fixed $\lambda<3/4$, two consequences describe where the susceptibility comes from. Weight pairs of sites by their disorder-averaged squared correlation. Under this probability law the squared Euclidean distance divided by $d$ tends to an exponential random variable of rate $(3-4\lambda)/2$. Next replace each bond independently with probability $\tau/d$, using a fresh standard Gaussian. Averaging the product of correlations before and after the change gives a mixed susceptibility. Divided by $d$, it tends to $2/(3-4\lambda+2\tau)$. Section~\ref{sec:profiles} gives the full displacement law and a two-temperature version. At $\beta=1$, refreshing a fraction $3/(2d)$ of the bonds asymptotically halves the susceptibility measured this way.

Section~\ref{mom:section} uses a different deletion argument for general symmetric disorder. For a fixed law with finite fourth moment $\mu_4$, it gives
\[
 \frac{\chi_d}{d}\longrightarrow\frac{2}{1+2\mu_4/3-4\lambda}
 \qquad\text{if }4\lambda<1+2\mu_4/3.
\]
Thus, at $\beta=1$, fair signs give $6/5$ in place of the Gaussian $2/3$. If $\mu_4$ is infinite, $\chi_d$ diverges but $\chi_d/d\to0$ for every fixed $\lambda$. These results concern a sequence of dimensions. They do not establish long-range order in a fixed dimension.
\section{Inverse susceptibility at the scale of four-step returns}
\label{win:section}

For $q<1$, summing over nonbacktracking walks gives the upper bound
$(1+m)/(1-q)$ on the susceptibility. At $q=1$ this sum diverges.
The first possible return of a nonbacktracking walk on $\Z^d$ is a
four-step square. Excluding these returns already changes the inverse
bound by order $D^{-2}$. We show that this is also the order of the
full correction, even for a range of $q$ slightly above one.

\begin{theorem}\label{win:theorem}
Consider the zero-field nearest-neighbor model on free boxes of side $L$
in $\Z^d$, with $D=2d$ and $K_e=\beta g_e/\sqrt D$ for independent
standard Gaussian $g_e$. Set $m=\E\tanh^2 K_e$ and $q=(D-1)m$.
Suppose that $\beta=\beta_d$ satisfies, for some fixed $0<\eta\le 1$,
\begin{equation}\label{win:range}
 q\longrightarrow 1,\qquad q\le 1+(1-\eta)D^{-2}.
\end{equation}
For the mean susceptibility $\chi$ of this box, write
\[
 \Delta_{d,L}=D^2\left(\frac{1}{\chi}-\frac{1-q}{1+m}\right),
 \qquad
 \chi_-=\liminf_{L\to\infty}\chi,\qquad
 \chi_+=\limsup_{L\to\infty}\chi.
\]
There is a finite $K_\eta$ such that
\begin{equation}\label{win:inverse}
 1\le \liminf_{d\to\infty}\liminf_{L\to\infty}\Delta_{d,L}
 \le \limsup_{d\to\infty}\limsup_{L\to\infty}\Delta_{d,L}
 \le K_\eta .
\end{equation}
Both volume envelopes have order
\begin{equation}\label{win:scale}
 B=\frac{1}{D^{-2}+(1-q)_+}.
\end{equation}
If $D^2(1-q)\to+\infty$, each satisfies
\begin{equation}\label{win:tree-limit}
 \chi_\pm=\frac{1+m}{1-q}
 \left(1+O\left(\frac{1}{D^2(1-q)}\right)\right).
\end{equation}
In particular, $\chi_-/d\to\infty$ whenever $0\le 1-q=o(1/d)$.
At $\beta=1+3/(4d)$ both $\chi_-$ and $\chi_+$ have order $d^2$.
For fixed $\lambda<3/4$ and $\beta=1+\lambda/d$,
\begin{equation}\label{win:fixed-lambda}
 \lim_{d\to\infty}\liminf_{L\to\infty}\frac{\chi}{d}
 =\lim_{d\to\infty}\limsup_{L\to\infty}\frac{\chi}{d}
 =\frac{2}{3-4\lambda}.
\end{equation}
\end{theorem}

The bounds leave the coefficient of the $D^{-2}$ correction
undetermined. We work directly with the two volume envelopes throughout.
The proof uses no comparison between temperatures.

For the upper bound on $\chi$, we count paths in Xu's
inequality~\eqref{eq:xu}. For the lower bound we pair a correlation
row with a sum of path products of lengths up to a small multiple of
$D^2$. Integrating a bond at the start of a path produces the desired
factor $m$ and an error involving the correlation across the deleted
bond. A direct $L^8$ estimate gives a factor $O(D^{-1})$ for this
correlation. To control the accumulation of errors over $O(D^2)$
steps, we need a factor $O(D^{-2})$ in the pairing. We therefore
isolate the three- and five-step paths across the missing bond and
average their signs against the rest of the test. A fourth moment
estimate controls the error for all the families of paths that remain
after a prescribed initial segment.

We take $\beta\ge 0$ by symmetry. Since $m\sim D^{-1}$, monotonicity
of $\E\tanh^2(sg)$ in $s\ge0$ gives $\beta/\sqrt D\to0$.
Dividing this expectation by $s^2$ and using the integrable bound $g^2$
then gives $\beta\to1$. Write $C^H_x=(C^H_{xy})_{y\in V(H)}$.
We use $\|\cdot\|_2$ on vectors for the Euclidean norm over endpoints
and $\|\cdot\|_p$ on scalars for the disorder $L^p$ norm.
Below, $K$ and $c$ denote positive constants that may change between
estimates. They are uniform in finite lattice subgraphs, deterministic
path families and edge orders for sufficiently large $D$ under
\eqref{win:range}, with dependence on $\eta$ allowed.

\subsection{Walk estimates and the upper bound on susceptibility}
\label{win:walks}

Let $p_j(z)$ be the probability that simple random walk from the origin
is at $z$ at time $j$. For fixed $r\ge1$ and a given neighbor $v$ of
the origin,
\begin{equation}\label{win:walk}
 \sup_z p_{2r}(z)\le p_{2r}(0)\le (2r-1)!!\,D^{-r},
 \qquad p_{2r-1}(v)=p_{2r}(0).
\end{equation}
The first inequality is Cauchy--Schwarz applied to the two halves of
the walk. In a return, all increments can be paired with their
opposites. Each pairing permits $D^r$ choices, giving the second
inequality. The equality follows by symmetry on conditioning on the
last step. A uniform nonbacktracking walk has $D$ choices initially
and $D-1$ at each later step. Given any past, the next $j$ increments
have law bounded by $(D/(D-1))^j$ times the simple walk law. In
particular, the last $2r$ steps alone bound the probability of any
prescribed endpoint by $O_r(D^{-r})$, regardless of the total length.

Write $M_H(x,y)$ for the sum of $m^{|\gamma|}$ over vertex-simple
paths from $x$ to $y$ in $H$, including the empty path for $x=y$.
Xu's squared-correlation bound~\cite[Corollary~2.2]{XuPath}
in the form~\eqref{eq:xu} gives
\[
 \E\|C^H_x\|_2^2\le \sum_y M_H(x,y)
 \le \sum_{\gamma\ \mathrm{simple\ from}\ x\ \mathrm{in}\ \Z^d}
           m^{|\gamma|}.
\]
All lattice graphs to which we apply the inequality are finite,
with zero field and independent symmetric couplings.
Counting all nonbacktracking walks bounds the last sum, for $q<1$, by
\begin{equation}\label{win:tree}
 U=1+\frac{Dm}{1-q}=\frac{1+m}{1-q}.
\end{equation}

To get a finite bound through $q=1$, divide the nonbacktracking walk
into disjoint consecutive blocks of fixed length $h\ge4$. In each
window of four steps the conditional probability, given the past
before the window, of closing a square is
\[
 r_D=\frac{D-2}{(D-1)^3}.
\]
After the first step the second must be perpendicular to it and the
last two are prescribed. Two distinct windows both close with
probability at most $r_D/(D-1)$, even if they overlap. Indeed,
just before the last step of the second window the earlier closure
is known and at most one direction closes the second.
Thus the conditional probability of a square in a block, including
the initial block, is at least
\[
 a_h=(h-3)r_D-\binom{h-3}{2}\frac{r_D}{D-1}.
\]
For large $D$ this is positive. Successive conditioning bounds the
probability of a simple walk of $n$ steps under the nonbacktracking
law by $(1-a_h)^{\lfloor n/h\rfloor}$. Put
\[
 H_h=\sum_{j=0}^{h-1}q^j,\qquad
 \delta_h=\frac{a_h q^h}{H_h},\qquad u_h=1-q+\delta_h.
\]
For $n\ge1$ we can weaken the exponent to $\lfloor(n-1)/h\rfloor$.
Summing in blocks then gives, whenever $u_h>0$,
\begin{equation}\label{win:blocks}
 \sum_{\gamma\ \mathrm{simple\ from}\ x\ \mathrm{in}\ \Z^d} m^{|\gamma|}
 \le 1+\frac{Dm H_h}{1-(1-a_h)q^h}
 =1+\frac{Dm}{u_h}.
\end{equation}
For fixed $h$, $D^2\delta_h\to 1-3/h$. Taking $h>6/\eta$ gives
$u_h\ge c_\eta/B$ for large $D$, hence
\begin{equation}\label{win:row-upper}
 \E\|C^H_x\|_2^2\le \sum_y M_H(x,y)\le K_\eta B.
\end{equation}
Moreover, $1-q+Dm=1+m$ yields
\[
 \left(1+\frac{Dm}{u_h}\right)^{-1}-\frac{1-q}{1+m}
 =\frac{\delta_h Dm}{(1+m)(1+m+\delta_h)}.
\]
This controls the reciprocal of the mean row sum uniformly in $L$.
Taking the lower limits in volume and dimension after multiplication
by $D^2$, then sending $h\to\infty$, proves the lower bound
in~\eqref{win:inverse}.

For an integer $1\le N\le D^2$ set
\begin{equation}\label{win:cutoff}
 A=\min(N,B),\qquad U_N=1+Dm\sum_{j=0}^{N-1}q^j .
\end{equation}
We will use the elementary estimates
\begin{equation}\label{win:sums}
 c A\le U_N\le K A,\qquad
 \sum_{n=1}^{2N}q^{n-1}\le K A,\qquad
 \sum_{n=1}^{2N}n q^{n-1}\le K A^2 .
\end{equation}
For $q\ge1$, $A=N$ and $q^{2N}\le e^2$. For $q<1$,
$\min(N,(1-q)^{-1})$ is comparable to $A$. The upper bounds follow
by using both the finite sums at $q=1$ and the infinite geometric
series and its derivative. The first $\lfloor A\rfloor$ powers of
$q$ are bounded below uniformly, giving the lower bound.

\subsection{Local moments after deleting a bond}
\label{win:local}

Let $G$ be a deterministic finite lattice graph, $e=xz$ one of its
edges and $H=G\setminus\{e\}$, retaining all vertices. Write
$u=C^H_{xy}$, $v=C^H_{zy}$ and $h=C^H_{xz}$. Multiplication of the
Gibbs weight on $H$ by $1+t_e\sigma_x\sigma_z$ gives
\begin{equation}\label{win:bond}
 C^G_{xy}=\frac{u+t_e v}{1+t_e h}.
\end{equation}
For fixed nonnegative integers $j,p$ we have
\begin{equation}\label{win:gaussian}
 \E\big[|t_e|^j(1-|t_e|)^{-p}\big]\le K_{j,p} D^{-j/2}.
\end{equation}
Indeed, $|t_e|\le |K_e|$ and $(1-|t_e|)^{-1}\le\exp(2|K_e|)$,
so this follows from boundedness of $\beta$ and Gaussian exponential
moments.

Fix a lattice subgraph $G_0$ and a terminal vertex $y$. Let
$\pi_j(x,y)$ be the probability that simple random walk from $x$
uses only edges of $G_0$ for $j$ steps and ends at $y$. These
probabilities refer to the original graph $G_0$ even when we delete
more edges.

\begin{lemma}\label{win:local-lemma}
For $G\subseteq G_0$ and $x,y\in V(G)$,
\begin{equation}\label{win:local-walk}
 F(G,x):=\|C^G_{xy}\|_8^2
 \le K\sum_{j=0}^{40}\pi_j(x,y)+K D^{-4}.
\end{equation}
In particular, if $a,b$ are neighbors with $ab$ absent from $G_0$,
then
\begin{equation}\label{win:missing}
 \|C^G_{ab}\|_8\le K D^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
We first derive, for $p=8$,
\begin{equation}\label{win:local-step}
 \|C^G_{xy}\|_p^2\le (1+K/D)\|u\|_p^2+(K/D)\|v\|_p^2 .
\end{equation}
Condition on the bonds of $H$ and expand the numerator
of~\eqref{win:bond} to the $p$th power. By symmetry of $t_e$,
a Taylor bound to second order on $(1+t_e h)^{-p}$ gives
$\E_e(1+t_e h)^{-p}\le 1+K/D$. Here the second derivative is
bounded on the interval between $0$ and $t_e$ by
$K(1-|t_e|)^{-p-2}$, so \eqref{win:gaussian} applies.
The first derivative bound similarly gives
$|\E_e[t_e(1+t_e h)^{-p}]|\le K/D$. For the linear term use
$|u|^{p-1}|v|\le |u|^p+|u|^{p-2}|v|^2$. For $j\ge2$ the term
of degree $j$ in $v$ is bounded in absolute conditional expectation by
\[
 K |u|^{p-j}(|v|/\sqrt D)^j
 \le K\left(\frac{|u|^{p-2}|v|^2}{D}
                 +\frac{|v|^p}{D^{p/2}}\right).
\]
Writing $f=\|u\|_8^2$ and $g=\|v\|_8^2$, H\"older's inequality
on $H$ now gives
\[
 \E|C^G_{xy}|^8
 \le (1+K/D) f^4+(K/D) f^3g + K g^4/D^4 .
\]
Increasing $K$, the fourth power of the right side
of~\eqref{win:local-step} bounds this expression.

Order the edges incident to $x$ deterministically as $xz_i$ and let
$H_i$ be the graph after removing the first $i$ of them. For $x\ne y$,
iterate~\eqref{win:local-step} at $x$ until it is isolated. Its final
correlation is zero in zero field, and $(1+K/D)^D$ is bounded, so
\[
 F(G,x)\le \frac{K}{D}\sum_i F(H_i,z_i).
\]
For $x=y$ we have $F=1$. Iterate this inequality for at most $40$
steps, stopping on hitting $y$. Each length-$j$ walk in the expansion
has weight at most $K^j D^{-j}$ and uses only edges of $G_0$.
Thus the stopped terms contribute at most the walk sum
in~\eqref{win:local-walk} times a fixed constant.

For each unfinished walk with endpoint $v$ and remaining graph $G'$,
boundedness of the correlation and~\eqref{eq:xu} give
\[
 F(G',v)\le \big(\E(C^{G'}_{vy})^2\big)^{1/4}
           \le M_{G_0}(v,y)^{1/4}.
\]
Give invalid walks weight zero. Jensen's inequality bounds the
remainder by
\[
 K\left(\sum_v p_{40}(v-x) M_{G_0}(v,y)\right)^{1/4}
 \le K\big(D^{-20}B\big)^{1/4}\le K D^{-4},
\]
using \eqref{win:walk}, path reversal and~\eqref{win:row-upper}.
This proves~\eqref{win:local-walk}. For the missing edge $ab$, lengths
zero and two are excluded by parity and length one is absent.
The length-three probability is at most $p_3(b-a)=p_4(0)$, and
all later lengths use the last four steps of the walk. Thus
$F(G,a)\le K D^{-2}$ with $y=b$, giving~\eqref{win:missing}.
\end{proof}

\subsection{The three- and five-step contributions}
\label{win:short}

For an edge set $I$ put $W_I=\prod_{e\in I}t_e$, with
$W_\varnothing=1$. Write $W_\gamma$ for the product on the edges of
a simple path $\gamma$.

\begin{lemma}\label{win:short-lemma}
Suppose $a,b$ are nearest neighbors with $ab$ absent from $G_0$.
Let $J_j$ be the sum of $W_\gamma$ over all vertex-simple paths of
length $j$ from $a$ to $b$ in $G_0$. Then
\begin{equation}\label{win:short-bound}
 \|C^{G_0}_{ab}-J_3-J_5\|_4\le K D^{-2}.
\end{equation}
\end{lemma}

\begin{proof}
Keep $y=b$ fixed. For each $G\subseteq G_0$ and each starting vertex
$x$ use the deterministic incident-edge order and deletions $H_i$
above. For an array $X(G,x)$ measurable in the bonds of $G$, define
\[
 (TX)(G,x)=\sum_i t_i X(H_i,z_i)\quad(x\ne y),\qquad
 (TX)(G,y)=0,\qquad t_i=t_{xz_i}.
\]
The deletion order gives
\begin{equation}\label{win:T}
 \|(TX)(G,x)\|_4^2\le \frac K D\sum_i\|X(H_i,z_i)\|_4^2 .
\end{equation}
Indeed, sum in reverse order. The tail $V$ of indices larger than
$i$ and $X_i=X(H_i,z_i)$ are jointly independent of $t_i$.
The odd powers of $t_i$ drop out and Cauchy--Schwarz gives
\begin{align*}
 \E(V+t_i X_i)^4
 &\le \|V\|_4^4 +6m\|V\|_4^2\|X_i\|_4^2+\E[t_i^4]\|X_i\|_4^4 \\
 &\le \big(\|V\|_4^2+(K/D)\|X_i\|_4^2\big)^2 .
\end{align*}
Taking square roots and iterating proves the estimate for any
summands $t_i X_i$ with $X_i$ measurable in $H_i$.

Write $C(G,x)=C^G_{xy}$ and $L(G,x)=\mathbf 1_{\{x=y\}}$.
Set $u_i=C^{H_i}_{xy}$, $v_i=C^{H_i}_{z_i y}$ and
$h_i=C^{H_i}_{xz_i}$. Telescoping~\eqref{win:bond} as the incident
edges are removed yields
\[
 C=L+TC+E_0,\qquad E_0(G,y)=0,
\]
where, for $x\ne y$,
\[
 E_0(G,x)=\sum_i
 \left(-t_i h_i u_i+
     \frac{t_i^2(h_i^2 u_i-h_i v_i)}{1+t_i h_i}\right).
\]
We claim that
\begin{equation}\label{win:error}
 \|E_0(G,x)\|_4^2\le \frac K{D^3}\sum_i
             \big(F(H_i,x)+F(H_i,z_i)\big).
\end{equation}
Apply~\eqref{win:missing} with $H_i$ as the ambient graph missing
$xz_i$ to obtain $\|h_i\|_8\le K/D$.
For the first terms use~\eqref{win:T} with $X_i=-h_i u_i$ and
$\|h_i u_i\|_4^2\le (K/D^2)F(H_i,x)$.
For each remaining term use $|h_i|^2\le |h_i|$, independence of $t_i$
and $\|t_i^2/(1-|t_i|)\|_4\le K/D$ from~\eqref{win:gaussian}.
Its $L^4$ norm is at most
\[
 \frac K{D^2}\big(\sqrt{F(H_i,x)}+\sqrt{F(H_i,z_i)}\big).
\]
Sum these norms and use Cauchy--Schwarz over at most $D$ indices to
obtain~\eqref{win:error}.

For $0\le k\le6$, iterate~\eqref{win:T} $k$ times from $(G_0,a)$
and use~\eqref{win:error} followed by~\eqref{win:local-walk}.
The first $k$ steps have weight at most $K^k D^{-k}$. In the average
$D^{-1}\sum_i$ in~\eqref{win:error}, the term at $x$ has at most
$D$ choices without taking a step, while the term at $z_i$ extends
the walk by one step. All continuations in~\eqref{win:local-walk}
are bounded using the same $G_0$. Concatenation therefore gives
\begin{align*}
 \|(T^k E_0)(G_0,a)\|_4^2
 &\le K D^{-2}\left[D^{-4}+
 \sum_{j=0}^{40}\big(\pi_{k+j}(a,b)+\pi_{k+1+j}(a,b)\big)\right]\\
 &\le K D^{-4},
\end{align*}
where we used the missing edge as in~\eqref{win:missing}. Similarly,
$\|C(G,x)\|_4^2\le F(G,x)$ gives
\[
 \|(T^7 C)(G_0,a)\|_4^2
 \le K\left[D^{-4}+\sum_{j=0}^{40}\pi_{7+j}(a,b)\right]\le K D^{-4}.
\]
Here the length-seven endpoint probability is bounded by
$p_7(b-a)=p_8(0)$, and longer walks use their last eight steps.

Thus $C^{G_0}_{ab}$ differs from $\sum_{j=0}^6(T^j L)(G_0,a)$
by $O(D^{-2})$ in $L^4$. Each surviving term follows a walk that
uses no edge twice and stops upon hitting $b$. Its length must be
three or five by parity and the absence of $ab$. A repeated vertex
would give a closed trail of at least four steps. Removing this
trail leaves at most one step from $a$ to $b$, which is impossible
in $G_0$. Conversely every simple path of these lengths occurs once.
After leaving a vertex, the path uses none of the other edges removed
there. This identifies the sum as $J_3+J_5$.
\end{proof}

\subsection{A truncated sum of path products}
\label{win:paths}

Fix a positive integer $N\le D^2$. We retain vertex-simple paths
$\gamma=(v_0,\ldots,v_n)$ of length $n\le N$ that satisfy
\begin{equation}\label{win:separation}
 \|v_i-v_j\|_1>12\qquad\text{whenever }|i-j|\ge40 .
\end{equation}
Every suffix still satisfies this condition. Also, a lattice ball of
radius six contains at most $40$ vertices of any retained path, since
the indices of vertices within the ball span at most $39$ steps.
The latter property will keep the number of choices for each extra
edge in a union of paths bounded independently of $D$.

Let $S_x$ be the sum of $m^{|\gamma|}$ over all retained paths from
$x$ in the box, including the empty path. If $x$ is at lattice distance
at least $N$ from each face, then
\begin{equation}\label{win:mass}
 U_N-K A^2/D^2\le S_x\le U_N.
\end{equation}
Indeed, all walks of length at most $N$ from this root stay in the box.
In $n$ nonbacktracking steps, a repeat at a gap smaller than four is
impossible. The chance of a repeat at any gap from four to eleven is
$O(nD^{-2})$ by conditioning before the final four steps of each such
segment. Larger gaps cost $O(n^2D^{-6})$ in total by the last twelve
steps. For gaps of at least $40$ the chance of violating
\eqref{win:separation} is $O(n^2D^{12}D^{-20})$ by the last $40$ steps
and the size of a ball of radius twelve. As $n\le D^2$, the total
loss in probability is $O(n/D^2)$. Multiplying by $Dm q^{n-1}$ at
each positive length and summing by~\eqref{win:sums} proves the claim.

For any deterministic subfamily $\mathcal P$ of retained paths from
one root $x$ in a lattice subgraph, define the endpoint vector
\begin{equation}\label{win:test}
 P_y=\sum_{\substack{\gamma\in\mathcal P\\ \gamma:x\to y}} W_\gamma .
\end{equation}
We allow the empty path in the family. We need uniform moment estimates
even when $x$ is close to the boundary or the family is small.

\begin{lemma}\label{win:moment-lemma}
There are absolute constants $c_0\in(0,1]$ and $K<\infty$ such that,
for large $D$ and $1\le N\le c_0D^2$, every such $\mathcal P$ satisfies
\begin{equation}\label{win:moments}
 \E\|P\|_2^2=\sum_{\gamma\in\mathcal P}m^{|\gamma|},
 \qquad \E\|P\|_2^4\le K A^2.
\end{equation}
\end{lemma}

The identity follows by independence and centering. A simple path
is determined by its starting vertex and its edge set, so distinct
paths have an edge appearing only once in their product. We prove
the fourth moment bound next.

\subsection{Counting four paths}
\label{win:four}

\begin{proof}[Proof of the fourth moment bound in Lemma~\ref{win:moment-lemma}]
Expanding $\E\|P\|_2^4$ gives ordered quadruples of paths from $x$
with endpoints $y_1,y_1,y_2,y_2$ in that order. The two labels
$y_1,y_2$ may coincide with each other or the root. By symmetry, a
nonzero contribution uses every edge twice or four times. All such
contributions are nonnegative. For the connected union $\mathcal U$ set
\[
 k=|V(\mathcal U)|-1,\qquad b=|E(\mathcal U)|-k,\qquad
 \alpha=\frac{\E t_e^4}{m}\le \frac K D .
\]
If $r$ edges occur four times, the weight is $m^{k+b}\alpha^r$.
The total number of distinct edges is $k+b\le 2N$. There are at most
eight path incidences at each vertex and at least two uses of each
edge, so the degree in $\mathcal U$ is at most four. Each lattice ball
of radius six contains at most $K_0=160$ vertices of $\mathcal U$.

\paragraph{A tree and its extra edges.}
The singleton union contributes at most one. For any other union
take an ordered depth-first spanning tree rooted at $x$.
Each of the $b$ edges outside the tree, called chords, joins a
descendant to a strict ancestor other than its parent. Indeed an
edge between different subtrees would have discovered the later
subtree while exploring the earlier one. Mark the descendant endpoint
of each chord as an origin and record the number of chords it sends
to ancestors. Let $s$ count the distinct origins.

Suppress vertices having just one child, except for the root, the
labels and the origins. Each edge of this smaller ordered tree, which
we call the skeleton, represents a chain of the initial tree. Let $M$
be the number of chains, $\ell$ the number of unlabeled leaves and
$t$ the number of distinct labeled vertices off the root. Every
unlabeled leaf is an origin. Otherwise it would have degree one in
$\mathcal U$ and could lie on no simple path from $x$ to a label.
There are at most $\ell+t$ leaves and at most $\ell+t-1$ branching
vertices, by counting children. Every nonroot skeleton vertex is a
label, an origin or a branching vertex. Consequently
\begin{equation}\label{win:chains}
 M\le t+s+\ell+t-1\le 3+s+\ell\le 3+2b .
\end{equation}
If the root branches, at most $\ell+t-2$ branching vertices lie
off the root. Hence $M\le2+s+\ell$ if the root
branches or $t\le1$.

For fixed $b$ there are at most $K^{b+1}$ decorated skeletons. An
ordered tree with $M$ edges has a parenthesis encoding of length $2M$.
At each vertex there are at most four subsets of labels and at most
five choices for the chord count by the degree bound. Each chain
has a length from $1$ to $2N$. Given an
eligible embedding of the resulting tree, each chord has at most
$K_0$ possible targets by the ball bound. After specifying all targets,
cut the chains also at any targets in their interiors. Each of the
four paths uses either all or none of each resulting piece, since
the interior vertices now have degree two in $\mathcal U$ and carry
neither root nor label. Assigning subsets of the four paths to at
most $M+b$ pieces and $b$ chords costs at most $16^{M+2b}$ choices.
The resulting edge sets determine the paths, giving at most $K^{b+1}$
quadruples per decorated embedded tree with targets specified.

For fixed chain lengths, generate each chain by an independent uniform
nonbacktracking walk, resetting the first direction at each chain
start. Before imposing any restrictions this gives
\[
 (D-1)^k\left(\frac{D}{D-1}\right)^M
\]
equally likely increment lists. To bound the number of embeddings
multiply this count by the probability of any necessary restrictions.
Including the weights and the preceding counting factors gives
\begin{equation}\label{win:embedding}
 K^{b+1}D^{-b}q^k\alpha^r
\end{equation}
times that probability as an upper bound, where we keep powers of
$\alpha$ only for guaranteed edges of multiplicity four. Indeed
$(D-1)^k m^{k+b}=q^k m^b$ and $\alpha\le1$ for large $D$.
For $q\le1$ retain $q^k$ as the product of $q^n$ over the respective
chain lengths $n$. For $q>1$ first use $q^k\le e^2$ since $k\le2N$,
then enlarge the length ranges separately. In either case an
unrestricted sum over one chain length costs at most $K A$
by~\eqref{win:sums}.

\paragraph{Origin and leaf restrictions.}
Expose increments in a fixed order with parents first, rejecting
partial embeddings that violate injectivity or the ball bound among
exposed vertices. At an origin the last step from its parent must
end adjacent to a strict ancestor other than that parent. There are
at most $K_0$ candidate ancestors within distance two of the parent,
and any two distinct lattice vertices have at most two common neighbors.
Thus this step costs at most $K/D$ in conditional probability.
We use this factor once per origin, regardless of its chord count.

For an unlabeled leaf let $a$ denote the preceding skeleton vertex.
Some chord from the leaf must reach a strict ancestor of $a$.
Indeed, the chain beyond $a$ has no label, and its interior vertices
have one child and send no chords. By comparability of chord endpoints,
only the leaf could send a chord into that interior. If all its chords
ended there or at $a$, this part of the tree would attach to the rest
of $\mathcal U$ only at $a$. No simple path from the root to a label
could enter and leave it through $a$.

For such a chain of length $n\ge5$, expose the last five steps together,
starting at $u$, in place of the single-step test. Among the strict
ancestors of $a$, at most $K_0$ lie within distance six of $u$. Each
such candidate $w$ is distinct from $u$, even when $u=a$. For fixed
$w$, comparison with simple walk gives
\[
 \Prob_u\{\text{the fifth step ends adjacent to }w\}
 \le K D p_6(w-u)\le K D^{-3}.
\]
The factor $D$ follows by adding a sixth step to $w$. For a realizable
nonzero six-step displacement, at least two increments are fixed by
the net displacement up to their positions. At most two canceling
pairs remain, so there are $O(D^2)$ increment lists. The five steps
end at the leaf with no intervening skeleton vertex, and the estimate
holds conditionally on the earlier steps. For $n\le4$ use the ordinary
one-step restriction. Summing over the possible lengths of the leaf
chain therefore costs at most
\[
 K\big(D^{-1}+N D^{-3}\big)\le K D^{-1}.
\]
Thus each unlabeled leaf removes a free length sum while retaining
the probability factor for its origin.

Successive conditional bounds multiply. For a fixed skeleton,
summing lengths in~\eqref{win:embedding} now gives the bound
\begin{equation}\label{win:ordinary}
 K^{b+1}D^{-b-s} A^{M-\ell}.
\end{equation}
When $M\le2+s+\ell$ this suffices. The only remaining case has a
root with one child and two distinct labels off the root. In this
case we need to remove one more factor $A$.

\paragraph{The initial chain when the root has one child.}
Let $a$ be the first skeleton vertex after the root and $n$ the length
of the chain from $x$ to $a$. This chain cannot end at an unlabeled
leaf, since the tree must contain both off-root labels.
Number its vertices by distance from $a$ along the chain, from $0$
at $a$ to $n$ at $x$, and put $G_*=20(b+1)$.

If $n\le G_*$ the length sum costs at most $G_*$, which is absorbed
in $K^{b+1}$. If $n>G_*$ and no chord targets an index greater than
$G_*$, the first $n-G_*$ edges from $x$ are bridges of $\mathcal U$.
The initial chain has no origin, branch or label in its interior,
and a chord crossing any of these edges would have to target an index
at least $G_*+1$. Both labels are beyond these bridges, so all four
paths use every one of them. Keeping $\alpha^{n-G_*}$ in
\eqref{win:embedding} bounds the length sum by a geometric series
uniformly in $D$. In both cases these length estimates remove the
initial chain's factor $A$ from~\eqref{win:ordinary}, at the cost
of increasing $K$.

It remains to consider $n>G_*$ with a chord target at an index
greater than $G_*$. Divide indices $1$ through $G_*$ into $b+1$
consecutive intervals of length twenty. At least one interval
$r_0+1,\ldots,r_0+20$ contains no chord target. Choose one such
interval. In the fixed order of exposure below $a$, beginning with
$a$ itself, let $w$ be the first origin sending a chord to an index
greater than $r_0+20$. There are at most $(b+1)b$ choices of interval
and $w$. For each candidate pair we impose only necessary conditions
on exposed increments. We take a union bound over the pairs, so we
never condition the unseen increments on the outcome of this choice
in a completed embedding.

Translate $a$ to the origin and generate the initial chain backwards,
from $a$ to $x$. Reversing the order of the increments and negating
them preserves the uniform nonbacktracking law and its independence
of the other chains. At the end, translation back to the prescribed
root is unique. For this count we keep translation-invariant
restrictions and discard the box and family restrictions.

\begin{enumerate}[label=\arabic*.]
\item Expose the initial chain from $a$ through index $r_0$.
Then expose the tree below $a$ in the fixed order through $w$.
Skip the origin tests at $a$, if applicable, and at $w$. Every
earlier origin other than $a$ must send its chords to already
exposed ancestors. The chosen interval has no target and $w$ is
the first origin using a farther index. Thus for those earlier
origins the usual tests apply, including the strict ancestor
condition for an unlabeled leaf. Test injectivity and the ball
bound only on exposed vertices.
\item Expose the remainder of the initial chain. Some vertex with
index greater than $r_0+20$ must be adjacent to the already placed
$w$. For a given such index the last twenty steps leading to it
give probability at most $K D\sup_z p_{20}(z)\le K D^{-9}$ of
adjacency. This uses the ordinary conditional nonbacktracking law
of the hidden segment, since all preceding tests used exposed
increments only. The union bound over at most $2N$ indices costs
$K N D^{-9}$.
\item Finish the other chains with the usual origin and leaf tests.
All required ancestors are now exposed when needed. The grouped
last five steps of a leaf contain no intervening skeleton vertex,
so this exposure order loses no further test.
\end{enumerate}

Compare these bounds for each fixed list of lengths, before summing.
Skipping the test at $a$ costs at most a factor $K D$, since $a$
is not an unlabeled leaf. At $w$ the loss is at most $K D^3$, even
for a long leaf. If $a=w$ we need only one loss. Together with the
adjacency test this gives a factor at most
\[
 K N D^{-5}\le K/A
\]
relative to the bounds used in~\eqref{win:ordinary}, since
$NA\le D^4$. This again removes the extra length sum. The number
of choices of interval and $w$ is absorbed into $K^{b+1}$.
After embedding, the number of lists of exact chord targets is
still at most $K_0^b$.

\paragraph{Summing the count.}
For every skeleton the resulting bound is at most
\[
 K^{b+1}D^{-b-s}A^{2+s}
 =K^{b+1}A^2\left(\frac A{D^2}\right)^s D^{s-b}.
\]
Using $0\le s\le b$ and including the number of skeletons with this
$b$, the total at level $b$ is bounded by
\[
 K^{b+1}A^2\max\left(\frac A{D^2},\frac1D\right)^b .
\]
All constants in this count can be taken absolute. Indeed the
bounds used only $m\sim 1/D$, $\beta\to1$, $q\le1+D^{-2}$ and
$N\le D^2$ along with the fixed separation distances.
Choose $c_0$ small and then $D$ large so that
$K\max(c_0,1/D)\le1/2$. The sum over $b$ for $N\le c_0 D^2$ is
bounded by $K A^2$, including the singleton term. This proves
\eqref{win:moments}.
\end{proof}

\subsection{Integrating one bond against a path sum}
\label{win:one-bond}

Let $G$ contain the edge $ab$ and put $H=G\setminus\{ab\}$ and
$h=C^H_{ab}$. Averaging \eqref{win:bond} against $t_{ab}$ by pairing
$t_{ab}$ with $-t_{ab}$ gives the exact vector identity
\begin{equation}\label{win:integrate}
 \E_{ab}\big[t_{ab} C^G_a\big]
  =mR(h)\big(C^H_b-h C^H_a\big),\qquad
 R(h)=\E_{ab}\left[\frac{t_{ab}^2}{m(1-t_{ab}^2 h^2)}\right].
\end{equation}
We will propagate $m C^H_b$ along a path. The following estimate
controls the remaining terms after the common factor $m$ is removed.

\begin{lemma}\label{win:one-bond-lemma}
For $1\le N\le c_0D^2$ let $P$ be the test~\eqref{win:test} for
any deterministic subfamily of retained paths in $H$ from $b$.
With the inner product over endpoints,
\begin{equation}\label{win:bond-error}
 \left|\E\left\langle P,(R(h)-1)C^H_b-R(h)h C^H_a\right\rangle\right|
 \le K D^{-2}\sqrt{A B}.
\end{equation}
\end{lemma}

\begin{proof}
By~\eqref{win:gaussian},
\[
 0\le R(h)-1
 =\frac{h^2}{m}\E_{ab}\left[\frac{t_{ab}^4}{1-t_{ab}^2 h^2}\right]
 \le K h^2/D .
\]
Thus $\|R(h)-1\|_4\le K D^{-3}$ by~\eqref{win:missing}.
Let $J_3,J_5$ be the sums from Lemma~\ref{win:short-lemma} in $H$.
Write
\[
 R(h)h=(R(h)-1)h+(h-J_3-J_5)+J_3+J_5 .
\]
For terms containing $R(h)-1$ or $h-J_3-J_5$, use $|h|\le1$,
\eqref{win:short-bound} and H\"older's inequality with exponents
$4,4,2$ on the scalar factor, $\|P\|_2$ and the correlation row norm.
By~\eqref{win:moments} and~\eqref{win:row-upper} the last two
norms contribute at most $K\sqrt A$ and $K\sqrt B$, respectively.
This gives~\eqref{win:bond-error} for those terms. For $J_3$ and
$J_5$ we use cancellation from signs on a fixed short path.

\paragraph{Common edges with a short path.}
Fix a path $p$ from $a$ to $b$ in $H$ contributing to $J_j$, for
$j=3$ or $5$. Split the family defining $P$ according to the exact
set $I\subseteq E(p)$ of edges shared with $p$. The part for $I$
is $W_I Q$, where $Q$ is a vector independent of the bonds on $p$.
For every $I$, including the empty set, we have
\begin{equation}\label{win:overlap}
 \E\|Q\|_2^2\le K A .
\end{equation}
To see this, a uniform nonbacktracking walk of length at most $N$
has expected visit count to any prescribed vertex at most
$6+K N D^{-3}$, uniformly in the starting vertex and incoming
direction. Count times zero through five directly, then apply
\eqref{win:walk} to the last six steps. At each visit the chance to
leave along a specified edge is at most $1/(D-1)$. Counting both
directions gives an upper bound $K/D$ for traversing a specified
unoriented edge. For a prescribed order of distinct edges, restart
this bound upon the first required traversal at each stage, keeping
the incoming direction. A union bound over at most $5!$ orders
therefore gives probability at most $K D^{-|I|}$ of using every
edge of $I$.

Multiplication by the nonbacktracking mass at each length and
\eqref{win:sums} bound the retained mass in the part for $I$ by
$K A D^{-|I|}$. By the second moment identity in~\eqref{win:moments}
and independence, this mass equals
\[
 \E\|W_I Q\|_2^2=m^{|I|}\E\|Q\|_2^2.
\]
Since $m\sim 1/D$ and $|I|\le5$, this proves~\eqref{win:overlap}.

\paragraph{Fixing relative spins on the short path.}
For $i\in V(p)$ prescribe $\sigma_i\sigma_a=s_i$ with $s_a=1$.
Write $z=(K_e)_{e\in E(p)}$ and hold all other bonds fixed.
Decomposing the row according to these relative spin configurations
gives
\begin{equation}\label{win:profile}
 C^H_a=\sum_s \rho_s(z) F_s,\qquad
 \rho_s(z)=\frac{A_s\exp\big(\sum_{e=uv\in E(p)} z_e s_u s_v\big)}{Z(z)} .
\end{equation}
Here $A_s>0$ depends only on the outside bonds, $Z$ is the sum of
the numerators, and each conditional row $F_s$ is independent of $z$.
Indeed, upon fixing the relative spins the terms on $p$ are constant.
Contract its $j+1$ vertices into one vertex $*$ representing
$\sigma_a$, multiplying each incident exterior coupling by the profile
sign at its endpoint on $p$. Discard all internal edges, whose terms
are constant. The row $F_s$ has entries $s_i$ on $p$ and elsewhere
the correlations of $*$ with the corresponding exterior vertices.

For each fixed $s$ the original, unweighted law of the outside bonds
still gives independent symmetric Gaussian couplings after these
sign changes. The contracted graph is loopless, and any parallel edges
retain separate identities. This is where the multigraph form of
Xu's bound~\cite[Corollary~2.2]{XuPath} enters. A simple path from $*$
into the exterior has at most $(j+1)D$ first-edge choices and must
then stay in the exterior lattice. Applying~\eqref{eq:xu} followed by
\eqref{win:blocks} to the remaining simple paths gives
\begin{equation}\label{win:profile-norm}
 \E\|F_s\|_2^2\le j+1+(j+1)Dm K B\le K B .
\end{equation}
This disorder expectation uses no reweighting by the probability
of the spin configuration $s$.

\paragraph{Averaging the signs.}
Every mixed derivative of $\rho_s$ in distinct coordinates of $z$
of order at most $j$ is bounded uniformly, independently of the
outside bonds. Indeed the corresponding derivatives of the numerator
and of $Z$ have absolute value at most $Z$. Differentiate $Z\rho_s$
and use the product rule inductively. Bounds for derivatives of
order $r$ are given by
\[
 M_0=1,\qquad M_r=1+\sum_{i=0}^{r-1}\binom ri M_i .
\]
Let $\E_p$ integrate just the bonds on $p$. In the product
$W_pW_I$, each edge in $I$ has a squared factor $t_e^2$, while
each missing edge $e\in E(p)\setminus I$ has one odd factor $t_e$.
Conditional on its magnitude, averaging over the sign of such an
edge replaces the dependence on $z_e$ in $\rho_s$ by a difference
of its values at $\pm|z_e|$ divided by two, with multiplier $|t_e|$.
The fundamental theorem of calculus bounds the difference after
division by two by $|z_e|$ times the supremum of the derivative.
Iterating over the distinct missing edges uses the corresponding
mixed derivative. Thus, uniformly in all outside bonds,
\begin{equation}\label{win:signs}
 \big|\E_p[W_p W_I \rho_s(z)]\big|
 \le K\big(\E|K_e t_e|\big)^{j-|I|}m^{|I|}
 \le K D^{-j},
\end{equation}
since $\E|K_e t_e|\le\E K_e^2=O(D^{-1})$.

For each $I,s$, the part of $\E\langle P,W_p C^H_a\rangle$ under
consideration is
$\E[\langle Q,F_s\rangle\,\E_p(W_pW_I\rho_s)]$.
By Cauchy--Schwarz on the outside bonds,
\eqref{win:overlap}, \eqref{win:profile-norm} and~\eqref{win:signs}
bound its absolute value by $K D^{-j}\sqrt{A B}$, allowing arbitrary
dependence between $Q$ and $F_s$. There are boundedly many subsets
and profiles per path. The number of paths of length $j$ is at most
\[
 D^j p_j(b-a)=D^j p_{j+1}(0)=O(D^{(j-1)/2})
\]
by~\eqref{win:walk}. Thus $J_3$ and $J_5$ contribute at most
$K D^{-2}\sqrt{A B}$ and $K D^{-3}\sqrt{A B}$, respectively.
This proves~\eqref{win:bond-error}.
\end{proof}

\subsection{The pairing and the volume limits}
\label{win:finish}

\begin{proposition}\label{win:pairing}
Let $1\le N\le c_0D^2$, and let $x$ be at lattice distance at least
$N$ from every face of the free box $G$. Let $W$ be the vector
\eqref{win:test} for all retained paths from $x$, with $S_x$ as
in~\eqref{win:mass}. Then
\begin{align}
 \E\langle W,C^G_x\rangle
 &\ge S_x-K U_N D^{-2}\sqrt{A B},\label{win:pair}\\
 \E\|C^G_x\|_2^2
 &\ge U_N-K D^{-2}\big(A^2+A\sqrt{A B}\big).\label{win:row-lower}
\end{align}
\end{proposition}

\begin{proof}
Group the paths by their first edge and apply~\eqref{win:integrate}.
Continue the expansion only on the term $m C^H_b$ of that identity.
After a prefix of length $i$ the prefactor is $m^i$ and the current
graph has exactly the $i$ used edges removed. The suffixes form
a deterministic subfamily of retained paths in that graph, still
with the original length cap $N$. A path stopping at the current
vertex contributes the diagonal entry $1$ times the prefactor.

For an extension by the edge $ab$, the remaining suffixes start at
$b$ and their path sum is independent of $t_{ab}$. Thus
\eqref{win:bond-error} bounds the absolute error for this extension
by $m^{i+1}K D^{-2}\sqrt{A B}$. Each nonempty prefix incurs this
charge exactly once. Since every such prefix is a nonbacktracking
walk of length at most $N$ from $x$, the sum of their masses is
at most $U_N$. All sums are finite. The stopping terms sum to $S_x$,
which proves~\eqref{win:pair}.

Finally, $\E\|W\|_2^2=S_x$ by~\eqref{win:moments}. Expanding
$\E\|C^G_x-W\|_2^2\ge0$ gives
\[
 \E\|C^G_x\|_2^2
 \ge 2\E\langle W,C^G_x\rangle-S_x
 \ge S_x-2K U_N D^{-2}\sqrt{A B}.
\]
Now use~\eqref{win:mass} and~\eqref{win:sums} to obtain
\eqref{win:row-lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{win:theorem}]
For fixed $D$ and $N$ the fraction of roots at distance at least $N$
from every face tends to one as $L\to\infty$. The other rows
contribute nonnegatively, so~\eqref{win:row-lower} applies to
$\chi_-$ as well. Take $N=\lfloor c D^2\rfloor$ with fixed
$0<c\le c_0$. Since $A\le c D^2$ and $B\le D^2$, the error in
\eqref{win:row-lower} is at most $K(c+\sqrt c)A$. By~\eqref{win:sums}
we can choose $c$ small enough depending on $\eta$ to make this
at most $U_N/2$. For large $D$ we have $A\ge(c/2)B$, so together
with~\eqref{win:row-upper} this yields
\begin{equation}\label{win:envelopes}
 c_\eta B\le\chi_-\le\chi_+\le K_\eta B .
\end{equation}

Suppose first that $\delta=1-q\ge D^{-2}$. Then $B$ is comparable
to $1/\delta$. With $U$ as in~\eqref{win:tree},
\[
 U-U_N=\frac{Dm q^N}{\delta}\le K_\eta B^2/D^2 .
\]
Indeed $N\ge cD^2/2$ for large $D$ and $u e^{-cu/2}$ is bounded
for $u=D^2\delta\ge1$. The error in~\eqref{win:row-lower} also has
order at most $K_\eta B^2/D^2$. It follows that
\[
 0\le U-\chi_+\le U-\chi_-\le K_\eta B^2/D^2,\qquad
 \frac1{\chi_-}-\frac{1-q}{1+m}
 =\frac{U-\chi_-}{U\chi_-}\le K_\eta D^{-2},
\]
where the denominator was bounded below by~\eqref{win:envelopes}.
If $\delta<D^{-2}$, condition~\eqref{win:range} gives
$|\delta|\le D^{-2}$ and $B\ge D^2/2$. Then~\eqref{win:envelopes}
directly gives the same upper bound on the reciprocal difference.
At each sufficiently large fixed $D$, $\chi$ lies between $1$ and
$K_\eta B$ uniformly in $L$, so the upper volume limit of $1/\chi$
is $1/\chi_-$ and its lower volume limit is $1/\chi_+$. This proves
the upper bound in~\eqref{win:inverse}. The square count
in Section~\ref{win:walks} gave the lower bound.

For $D^2\delta\to+\infty$, division of the estimate on
$U-\chi_\pm$ by $U$ proves~\eqref{win:tree-limit}.
If $0\le\delta=o(1/d)$, then $B/d\to\infty$, so the same holds
for $\chi_-/d$ by~\eqref{win:envelopes}.

To read these estimates at fixed $\lambda$, use
\[
 \tanh^2 z=z^2-\frac23z^4+\frac{17}{45}z^6+O(|z|^8).
\]
The remainder bound holds globally by Taylor expansion near zero
and boundedness of $\tanh^2$ away from zero. The Gaussian moments of
orders two, four and six are $1,3,15$, respectively, and hence for
bounded $\beta$,
\begin{equation}\label{win:m-expansion}
 m=\frac{\beta^2}{D}-\frac{2\beta^4}{D^2}
        +\frac{17\beta^6}{3D^3}+O(D^{-4}).
\end{equation}
For $\beta=1+2\lambda/D$ this gives
\begin{equation}\label{win:q-expansion}
 q=1+\frac{4\lambda-3}{D}
    +\frac{4\lambda^2-20\lambda+23/3}{D^2}+O(D^{-3}).
\end{equation}
At $\lambda=3/4$, $q=1-61/(12D^2)+O(D^{-3})$, giving order $d^2$
for both envelopes by~\eqref{win:envelopes}. For fixed $\lambda<3/4$,
$D(1-q)\to3-4\lambda$. Using $D=2d$ in~\eqref{win:tree-limit}
gives~\eqref{win:fixed-lambda}.
\end{proof}
\section{Volume limits, spatial profiles and changes of disorder}\label{sec:profiles}

\subsection{Removing the outer boundary}
Let $c_n$ be the number of $n$-step vertex-simple walks from the origin in $\Z^d$, with $c_0=1$, and set $\mu_d=\limsup_n c_n^{1/n}$. The next argument follows Xu's comparison by changing distant edges for the cubic fair-sign model \cite[Theorem~1.1 and Sections~2--3]{XuWhite}. We give the details for general symmetric bonds and include periodic boxes.

\begin{proposition}\label{prop:volume}
Fix $d$ and independent identically distributed symmetric interactions $K_e$ with $\E|K_e|<\infty$. If $m\mu_d<1$, then the mean susceptibility has the same finite limit on free and periodic boxes.
This condition holds for all sufficiently large $d$ in the ranges of Theorems~\ref{win:theorem} and~\ref{mom:theorem}.
\end{proposition}

\begin{proof}
Put $T(r)=\sum_{n\ge r}c_nm^n$. It decreases exponentially. A simple path in a torus of side at least three lifts to a simple path in the lattice. Thus the same count bounds the number of such paths from a fixed site in both geometries and in their subgraphs.

For a local function $|f|\le1$ supported on a set $A$, change a distant interaction $K_e$ to $sK_e$ for $e=uv$ and $0\le s\le1$. Differentiating its expectation gives $K_e\Cov(f,\sigma_u\sigma_v)$. Suppose both endpoints are at distance at least $r\ge1$ from $A$. By spin symmetry, the covariance equals the covariance of $f$ and $\sigma_v$ given $\sigma_u=+1$ when $f$ is even. We need only $f=\sigma_x\sigma_y$. Delete $u$ after fixing it, conditioning on its incident bonds. The induced fields are then deterministic, independent of the remaining bonds.

The conditional covariance is the half-difference of the conditional means of $f$ given the two values of $\sigma_v$, multiplied by $1-\av{\sigma_v}^2$ in the pinned law. By Xu \cite[Theorem~2.1]{XuPath}, its conditional second moment over the remaining interactions is at most $T(r)$. Indeed the sign bound holds for every fixed field at fixed magnitudes, and averaging the latter gives a factor $m$ per edge on a simple path from $v$ stopped on hitting $A$. Thus the expected absolute cost of removing $e$ is at most $\E|K_e|\sqrt{T(r)}$, by integration.

Cut the edges across a cube of radius $n$ about the starting site, with $A$ a fixed distance from that site. In periodic volume take $n\le L/4$. Couple the inner bonds with those in a free box. There are $O_d(n^{d-1})$ cuts at distance at least $n-O_A(1)$. Earlier cuts only remove edges, so their total cost tends to zero uniformly over outer boxes. This proves convergence in disorder mean of each local two-point function by a Cauchy comparison, hence convergence of its mean square. A vanishing fraction of starting sites in free boxes are too close to a face for any fixed inner cube. Finally, by \eqref{eq:xu} the expected row mass at graph distance at least $r$ is at most $T(r)$, since a path contributes to just one endpoint. Taking $r\to\infty$ after the volume limit proves the assertion.

For $q<1$ the criterion follows from $\mu_d\le D-1$. In the remaining range, the block estimate preceding \eqref{win:blocks} gives $m\mu_d\le q(1-a_h)^{1/h}<1$ for fixed $h>6/\eta$ and sufficiently large $d$.
\end{proof}

\subsection{The distribution of displacements}

In the rest of this section the bonds are Gaussian and the boxes are free. Take $\beta=1+\lambda/d$ with fixed $\lambda<3/4$. Put $a=(3-4\lambda)/2$.

\begin{theorem}\label{thm:space}
Give $(x,z)$ probability $\E[(C^G_{x,x+z})^2]/(|G|\chi)$, with zero mass when $x+z\notin G$. The following experiment approximates this distribution in total variation, with error tending to zero as $L\to\infty$ and then $d\to\infty$. Draw $x$ uniformly, independently of $T$ exponential of rate $a$. Conditional on $T$, let each coordinate of $z$ be the difference of two independent Poisson variables of mean $T/2$, independently across coordinates. In particular, in the same limits,
\[
 \Prob\big(\|z\|_2^2>sd\big)\longrightarrow e^{-as},\qquad s\ge0 .
\]
\end{theorem}
\begin{proof}
Let $B_n$ count nonbacktracking lattice walks of length $n$ between its two indices, with adjacency matrix $A$ and $P=A/D$. The standard walk identity \cite[Section~2.2]{Fitzner} follows by taking $B_0=I$, $B_1=A$, $B_2=A^2-DI$ and $B_n=B_{n-1}A-(D-1)B_{n-2}$ for $n\ge3$. The subtracted term counts forbidden last reversals, with $D-1$ choices after a nonempty prefix. Summing gives
\[
 H(z):=\sum_{n\ge0}m^n B_n(0,z)
 =\frac{1-m^2}{1+(D-1)m^2}(I-rP)^{-1}(0,z),
 \qquad r=\frac{Dm}{1+(D-1)m^2}.
\]
Its total mass is $U$. By \eqref{eq:xu} it dominates the numerator $\E[(C^G_{x,x+z})^2]$ for each $x$. Start with a uniform $x$ and an independent displacement with law $H/U$. Accept with probability $\E[(C^G_{x,x+z})^2]/H(z)$. This gives the desired law on acceptance. The rejection probability, hence an upper bound on total variation, is $1-\chi/U$, which tends to zero by Theorem~\ref{win:theorem}.

Under $H/U$ the displacement is that of simple random walk stopped after an independent geometric number of steps with probabilities $(1-r)r^n$, $n\ge0$. Mix a Poisson variable of mean $dT$ over an exponential time $T$ of rate $d(1-r)/r$ to obtain exactly this geometric law. Splitting among the $2d$ directions gives the stated coordinate representation. The mixing rate is
\[
 d(1-r)/r=(1-m)(1-q)/(2m)=a+O_\lambda(d^{-1}).
\]
The exponential densities converge in $L^1$, so replacing the rate by $a$ changes total variation by $o(1)$ even for the complete experiment. Given $T$, the coordinate squares have mean $T$. The law of large numbers and continuity of the exponential law give the last assertion.
\end{proof}

\subsection{Perturbing the couplings}

Let $\lambda_1,\lambda_2<3/4$ be fixed. At inverse temperatures $\beta_i=1+\lambda_i/d$, couple the two Gaussian bond configurations independently from edge to edge. Either retain each bond with probability $\rho$ and otherwise replace it by an independent copy, or take a jointly normal pair with correlation $\rho$. We use the two perturbations studied in \cite[Definition~1.2]{CKS}. Write $C_i(x,y)$ for the resulting two correlations and put
\[
 \chi_{12}=\frac1{|G|}\sum_{x,y\in G}\E[C_1(x,y)C_2(x,y)].
\]
The mixed susceptibility measures the mean square of the site overlap between independent samples given the two systems, multiplied by the volume. For fixed-dimensional overlap fluctuations under such perturbations see also \cite{XuNoise}.

\begin{theorem}\label{thm:noise}
If $\rho=\rho_d=1-\tau/d+o(d^{-1})$ with $\tau\ge0$, then
\[
 \lim_{d\to\infty}\lim_{L\to\infty}\frac{\chi_{12}}d
 =\frac{2}{3-2(\lambda_1+\lambda_2)+2\tau}.
\]
\end{theorem}
\begin{proof}
The inner limit exists for all sufficiently large $d$. Apply the local comparison of Proposition~\ref{prop:volume} to each marginal and Cauchy--Schwarz to the row tails. We give a direct path proof of the outer limit.

Fix $T>0$ and $N=\lfloor TD\rfloor$. At any root at least $N$ from the faces, let $W_i$ be the retained test of Proposition~\ref{win:pairing} at temperature $i$, with exactly the same deterministic paths for both temperatures. Use subscripts $i$ for $m,q,U,U_N,S_x$ at that temperature. Since $A,B,U_{N,i}=O_T(D)$ in the notation of Section~\ref{win:section}, \eqref{win:pair} gives
\[
 \E\|C_i(x,\cdot)-W_i\|_2^2
 \le U_i-S_{x,i}+O_T(1)
 \le U_i-U_{N,i}+O_T(1).
\]
Here we used $\E\|W_i\|_2^2=S_{x,i}$ and \eqref{win:mass}. The omitted tail is $Dm_i q_i^N/(1-q_i)$, bounded by $K D e^{-cT}$ with $c>0$ depending on the two fixed parameters. By Cauchy--Schwarz, replacing both rows in their expected inner product by $W_1,W_2$ costs at most $K D e^{-cT/2}+O_T(\sqrt D)$. The remaining roots have vanishing fraction as $L\to\infty$ at fixed $d,T$, and the absolute mixed row expectation is at most $\sqrt{U_1U_2}$.

Put $b=\E[t_{1,e}t_{2,e}]$. Each unpaired edge has mean zero, so only identical paths survive in $\E\langle W_1,W_2\rangle$. The surviving weight is $b^n$ at length $n$. We have $0\le b\le\sqrt{m_1m_2}$ for large $d$ by symmetry and positive correlation in the two couplings.

In fact Taylor expansion of the two hyperbolic tangents, with $O(|z|^5)$ remainder after the cubic term, gives
\[
 b=\frac{\rho\beta_1\beta_2}{D}
   -\frac{\rho(\beta_1^3\beta_2+\beta_1\beta_2^3)}{D^2}
   +O(D^{-3}).
\]
For either coupling, $\E[g_1^3g_2]=\E[g_1g_2^3]=3\rho$, and all remainder moments are bounded by Gaussian marginal moments. Hence
\[
 1-(D-1)b
 =\frac{3-2(\lambda_1+\lambda_2)+2\tau+o(1)}D.
\]
The weight of the discarded nonbacktracking walks through length $N$ at parameter $b$ is at most the geometric mean of the corresponding losses $U_{N,i}-S_{x,i}$ by Cauchy--Schwarz on walks. This is $O_T(1)$. The remaining geometric tail beyond $N$ is at most $KDe^{-cT}$, decreasing $c$ if needed. We conclude that
\[
 \limsup_{L\to\infty}\left|\chi_{12}-\frac{1+b}{1-(D-1)b}\right|
 \le KDe^{-cT/2}+O_T(\sqrt D).
\]
Divide by $d$, take $d\to\infty$, then $T\to\infty$.
\end{proof}
\section{Susceptibility for symmetric bonds of finite variance}
\label{mom:section}

The length scale for the path expansion is the reciprocal gap
$H=(1-q)^{-1}$. For heavy-tailed bonds it can be much smaller than $d$.
We give a proof that uses paths of length of order $H$ and allows the
bond law to change with the dimension.

\begin{theorem}\label{mom:theorem}
Let $G$ be the free box of side $L$ in $\Z^d$ with zero field and
nearest-neighbor couplings $K_e=\beta g_e/\sqrt D$, where $D=2d$,
$\beta=1+\lambda/d$ and $\lambda\in\R$ is fixed. In each dimension
let the $g_e$ be iid symmetric real variables with $\E g_e^2=1$.
Write $t_e=\tanh K_e$, $m=\E t_e^2$ and $q=(D-1)m$. Suppose
\[
  q\longrightarrow 1,\qquad 1-q\ge c/d
  \quad\text{eventually for some fixed }c>0 .
\]
Set
\[
  H=\frac{1}{1-q},\qquad W=1+DmH=(1+m)H,\qquad
  X_x=\sum_{y\in G}\E[(C^G_{xy})^2].
\]
For fixed $A>0$ let $N=\lfloor AH\rfloor$. For all sufficiently large
$d$ we have $X_x\le W$ at every vertex and
\begin{equation}\label{mom:bulk}
  X_x\ge 1+DmH(1-q^N)-O_{A,c,\lambda}(H^{5/4}/\sqrt D)
  \qquad \text{if }\operatorname{dist}_1(x,G^c)>N .
\end{equation}
At distance $N$ the same estimate holds with $q^{N-1}$ in place of
$q^N$. The constants are independent of the bond law and the box.
For $\chi=|G|^{-1}\sum_{x\in G}X_x$ we have
\begin{equation}\label{mom:limit}
  \lim_{d\to\infty}\liminf_{L\to\infty}\frac{\chi}{W}
  =\lim_{d\to\infty}\limsup_{L\to\infty}\frac{\chi}{W}=1 .
\end{equation}
\end{theorem}

\begin{corollary}\label{mom:fixed}
Fix the law of $g_e$ independently of $d$, and put $\mu_4=\E g_e^4$.
If $\mu_4<\infty$ and $a=1+2\mu_4/3-4\lambda>0$, then
\[
  \lim_{d\to\infty}\liminf_{L\to\infty}\frac{\chi}{d}
  =\lim_{d\to\infty}\limsup_{L\to\infty}\frac{\chi}{d}
  =\frac{2}{a}.
\]
For standard Gaussian bonds this gives $2/(3-4\lambda)$ when
$\lambda<3/4$. If $\mu_4=\infty$, then for every fixed $\lambda$
we have \eqref{mom:limit} with $W\sim H\to\infty$ and $H=o(d)$.
In particular, at $\beta=1$ the equivalent \eqref{mom:limit} holds
for every fixed symmetric law of variance one.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{mom:fixed}]
With the law fixed, $D\tanh^2(\beta g_e/\sqrt D)\to g_e^2$ pointwise
and is bounded by $\beta^2 g_e^2$. Thus $Dm\to1$ and $q\to1$.
The function $f(z)=z^2-\tanh^2 z$ is nonnegative and $O(z^4)$
globally, with $f(z)/z^4\to2/3$ at zero. Consequently
\[
  D^2(\beta^2/D-m)=D^2\E f(K_e)\longrightarrow \tfrac23\mu_4
\]
by dominated convergence for finite $\mu_4$ and Fatou's lemma for
infinite $\mu_4$. Since
\[
  D(1-q)=D(1-\beta^2)+\beta^2+D(D-1)\E f(K_e),
\]
the limit of $D(1-q)$ is $a$ in the finite case and $+\infty$
in the infinite case. In both regimes of the corollary the gap
hypothesis holds. The assertions follow from \eqref{mom:limit}
and $W/H=1+m\to1$.
\end{proof}

\subsection{Repeated edges and the choice of paths}

We return to the possibly varying laws in Theorem~\ref{mom:theorem}.
We will compare the correlation row with a vector of path sums by
estimating their expected inner product. To control the variance
of the squared norm of the path vector, we must sum over four
paths. Each edge shared by all four contributes $\E t_e^4$.
The key estimate is
\begin{equation}\label{mom:rho}
  1\le \rho=\frac{\E t_e^4}{m^2}=O(D/H).
\end{equation}
Even if $\rho$ diverges, this keeps $N\rho/D$ bounded.
All implicit constants below may depend on $A,c,\lambda$.

Indeed, writing $s=|\tanh z|$, integration of
$(1-u^2)^{-1}\ge 1+u^2$ gives $|z|\ge s+s^3/3$ and hence
$f(z)\ge 2s^4/3$. It follows that
\[
  \tfrac23\E t_e^4\le\frac{\beta^2}{D}-m
  =\frac{\beta^2-1}{D}-\frac{1}{D(D-1)}+\frac{1}{(D-1)H}.
\]
Now $H\to\infty$, $H\le D/(2c)$ and $m\sim D^{-1}$, giving
\eqref{mom:rho} by the displayed bound and Jensen's inequality.

Let $p_r(z)$ denote the $r$-step transition probability of simple
random walk from $0$ to $z$ in $\Z^d$. For $\ell\ge r$,
\begin{equation}\label{mom:walk}
  \sup_z p_\ell(z)\le\sup_z p_r(z)\le r!D^{-\lceil r/2\rceil}.
\end{equation}
The first inequality follows by convolution. To get the second,
pair off opposite steps in a walk of displacement $z$. The displacement
fixes the remaining steps as a multiset, and each of at most
$\lfloor r/2\rfloor$ pairs needs only one direction. There are at
most $r!$ orders. For walks of total length $\ell\le 2N$, the
weight $m^\ell$ is at most a constant times their simple random walk
probability, since $(Dm)^\ell\le (D/(D-1))^{2N}=O(1)$.
For a nonbacktracking walk with uniform first step and subsequent
steps uniform among the allowed directions, the probability of
any specified block of $r$ steps conditional on the past is at most
$(D/(D-1))^r$ times its simple random walk probability. In particular,
conditioning before the last eight steps of any lag of at least eight
bounds the probability of arrival at a given site by $O(D^{-4})$.

Call a path \emph{admissible} if it is vertex-simple and visits
at most $40$ vertices in every lattice $\ell^1$-ball of radius eight.
Subpaths inherit this property. Let $\tau_x$ be the sum of $m^{|p|}$
over admissible paths $p$ in $G$ starting at $x$ of length $|p|\le N$,
including the path of length zero. We claim that
\begin{equation}\label{mom:mass}
  \tau_x=1+DmH(1-q^N)-O(H^2/D^2)
  \qquad\text{if }\operatorname{dist}_1(x,G^c)>N.
\end{equation}
In the full lattice the total mass of nonbacktracking walks of length
$k\ge1$ from $x$ is $Dm q^{k-1}$. The sum over all lengths including
zero is $W$, which bounds the simple path mass from any root in any
lattice subgraph. In the bulk all walks through length $N$ fit in $G$.

For a nonbacktracking walk through length $N$, a repeat requires a lag
of at least four by bipartiteness and the ban on immediate reversals.
Summing \eqref{mom:walk} with the block comparison over lags four
through seven, then using the last eight steps for longer lags, bounds
the probability of a repeat by $O(ND^{-2}+N^2D^{-4})$.
If a simple path violates the ball condition, two visits at least
$40$ steps apart are at distance at most $16$. Given the walk up to
$40$ steps before the latter visit, there are $O(D^{16})$ possible
targets, each of probability $O(D^{-20})$. The union bound over time
pairs costs $O(N^2D^{-4})$. Thus the fraction lost at any length
up to $N$ is $O(H/D^2)$, proving \eqref{mom:mass} since $W=O(H)$.

\subsection{Deletion along a path}

We keep track of the loss in the sign average underlying Xu's
path bound \eqref{eq:xu} \cite[Corollary~2.2]{XuPath}. Each vertex
deletion creates fields on the remaining graph. The magnetization
in these fields controls the error when pairing the correlation
with the path sum.

Represent $K_e$ as its magnitude times an independent fair sign,
including at magnitude zero. For any simple prefix
$p=(x_0=x,\ldots,x_k=v)$ in $G$, delete $x_0,\ldots,x_{k-1}$ to
form $G_p$. Give each surviving vertex the field obtained by summing
fresh independent couplings over its edges to the deleted set,
omitting the edge $x_{k-1}v$ if $k>0$. Write $h_p$ for these
fields, independent of all couplings internal to $G_p$. In the
resulting Gibbs measure put
\[
  M_p=\langle\sigma_v\rangle,\qquad
  \Delta_p(y)=\tfrac12\big(
    \langle\sigma_y\mid\sigma_v=1\rangle-
    \langle\sigma_y\mid\sigma_v=-1\rangle\big).
\]
Extend $\Delta_p$ by zero outside $G_p$. Then $\Delta_p(v)=1$
and $\Delta_{(x)}(y)=C^G_{xy}$ by spin reversal.

For each nonempty prefix let $s$ be independent of this system, with
the law of $|t_e|$ biased by $t_e^2/m$. Thus
$\E_* \phi(s)=\E[t_e^2\phi(|t_e|)]/m$, where $\E_*$ includes
the extra draw. Define
\[
  b_p=\frac{1-M_p^2}{1-s^2M_p^2},\qquad
  U_p=\E\|\Delta_p\|_2^2,\qquad
  L_p=\E_*[(1-b_p^2)\|\Delta_p\|_2^2],
\]
using $U_p$ also for the empty prefix $(x)$. All couplings and fields
are finite almost surely, so $|M_p|,s<1$. In particular
\begin{equation}\label{mom:b}
  0\le b_p\le1,\qquad
  1-b_p=\frac{M_p^2(1-s^2)}{1-s^2M_p^2}\le M_p^2 .
\end{equation}

\begin{lemma}\label{mom:deletion}
For $e=vw$ in $G_p$ write $pe$ for the extension of $p$ to $w$.
Then
\begin{align}
  U_p&\le 1+\sum_{e=vw\text{ in }G_p}m(U_{pe}-L_{pe}),
     \label{mom:rec}\\
  X_x+\sum_{p\ne(x)}m^{|p|}L_p&\le W.
     \label{mom:loss}
\end{align}
The sum in \eqref{mom:loss} runs over all nonempty simple prefixes
from $x$, without a length cutoff.
\end{lemma}

\begin{proof}
Condition on everything except the signs on the edges incident to
$v$ in $G_p$. For $y\ne v$ in $G_p$ let $f_y(z)$ be the mean of
$\sigma_y$ after removing $v$ and using fields $z$. Let $h$ be
the restriction of $h_p$ to this graph and $r$ the vector whose
entry at each neighbor is the coupling from $v$, zero elsewhere.
Conditioning on the spin at $v$ gives
\[
  \Delta_p(y)=\tfrac12\big(f_y(h+r)-f_y(h-r)\big).
\]
This is centered under reversal of all the incident signs.

Fix $e=vw$. Write $r_0$ for $r$ with the contribution of $e$
removed and $\partial_e$ for the half-difference between signs
$+1$ and $-1$ on $e$. In the graph without $v$, let $M_w(z)$
be the mean at $w$ and $\Delta_w(y,z)$ the half-difference of
the conditional means at $y$ for the two pins at $w$.
Adding a field $u$ at $w$ leaves both conditional means unchanged
and changes $M_w(z)$ to
$\tanh(\operatorname{arctanh} M_w(z)+u)$. Taking the half-difference
for $u=\pm |K_e|$ in each of the two terms above gives, with
$z_\delta=h+\delta r_0$,
\begin{equation}\label{mom:sign}
  \partial_e\Delta_p(y)=\frac{|t_e|}{2}
     \sum_{\delta=\pm1}
       \frac{1-M_w(z_\delta)^2}{1-|t_e|^2 M_w(z_\delta)^2}
       \Delta_w(y,z_\delta).
\end{equation}
After averaging the remaining randomness, each $z_\delta$ has the law
of $h_{pe}$ jointly with the residual couplings and independently
of $|t_e|$. Indeed, the fields from the earlier deleted vertices
survive at every vertex except $v$, and the other edges out of $v$
supply fresh symmetric summands.

For a centered function of independent fair signs the second moment
is bounded by the sum of the second moments of its sign
half-differences. Expanding in products of distinct signs shows
that the sum counts the square of each nonconstant coefficient
once for each sign in its product. Apply this inequality to
$\Delta_p(y)$, then Jensen's inequality to the average over $\delta$
in \eqref{mom:sign}. The factor $|t_e|^2$ in the square gives $m$
times the biased expectation. Summing over $y\ne v$ gives a
contribution at most $m\E_*[b_{pe}^2\|\Delta_{pe}\|_2^2]$ for
each $e$. Adding $\Delta_p(v)^2=1$ proves \eqref{mom:rec}.
Multiplying by $m^{|p|}$ and summing over the finite tree of all
simple prefixes cancels every $U_p$ except $U_{(x)}=X_x$.
The remaining path mass is at most $W$, proving \eqref{mom:loss}.
\end{proof}

\begin{lemma}\label{mom:field}
For $u_p=\E M_p^2$ we have
\begin{equation}\label{mom:returns}
  \sum_{p\ne(x)}m^{|p|}u_p=O(H/D^2)
\end{equation}
over the same unrestricted set of simple prefixes.
\end{lemma}

\begin{proof}
Contract the deleted vertices into a single vertex $\partial$,
retaining just the edges internal to $G_p$ and the crossing edges
used to generate $h_p$. Keep parallel edges distinct. Pinning
$\sigma_\partial=1$ gives precisely the field law above, so by spin
reversal $M_p$ has the law of the zero-field correlation between $v$
and $\partial$ in this multigraph. Thus \eqref{eq:xu} bounds $u_p$
by the mass of simple paths from $v$ to $\partial$. One can also
obtain this bound directly by keeping just the target coordinate
in the proof of \eqref{mom:rec}, using $b_{pe}^2\le1$ and stopping
at the target. That proof works with
parallel edges because their fields add and their signs are distinct.

Lift the last edge of such a path to its actual endpoint $x_i$ in
the deleted prefix. Concatenating the prefix with the lifted path
produces an initial segment to $x_i$ followed by a return to $x_i$
of some length $r$. The omitted edge $x_{k-1}v$ precludes an
immediate reversal at the join $v$. Hence the return is
nonbacktracking and has length at least four. For a given initial
segment and ordered return, specifying the join recovers the two
paths, and there are at most $r$ choices. If $B_r$ is a
nonbacktracking walk from zero, it follows that
\[
  \sum_{p\ne(x)}m^{|p|}u_p
  \le W\sum_{r\ge4} r Dm q^{r-1}\Prob(B_r=0)
  =O\big(H(D^{-2}+H^2D^{-4})\big).
\]
Here the initial segment has total mass at most $W$. For $4\le r<8$
we used \eqref{mom:walk} and the block comparison, and for $r\ge8$
we used the last eight steps and $\sum_{r\ge1}r q^{r-1}=H^2$.
Since $H=O(D)$ this gives \eqref{mom:returns}.
\end{proof}

\subsection{Variance of the squared path norm}

The continuations allowed after a given prefix depend on the whole
prefix. We therefore need a variance bound uniform over deterministic
choices of paths.

\begin{lemma}\label{mom:variance}
In a finite lattice subgraph, let $\mathcal P$ be any deterministic
family of positive-length admissible paths of length at most $N$
from a root $j$. Set
\[
  T_j=1,\qquad
  T_y=\sum_{\substack{P\in\mathcal P\\P\text{ ends at }y}}
            \prod_{e\in P}t_e \quad (y\ne j),\qquad
  R=\sum_y T_y^2 .
\]
Then, uniformly over these choices,
\[
  \E R=1+\sum_{P\in\mathcal P}m^{|P|}\le W,\qquad
  \Var R=O(H).
\]
\end{lemma}

\begin{proof}
The mean follows by orthogonality under the independent signs,
since a simple path is determined by its root and edge set.
For the variance we expand $\E[(R-1)^2]$ over ordered quadruples
of paths from $j$ to $y,y,z,z$, allowing $y=z$. We shall separate
the terms that are bounded by $(\E[R-1])^2$ and show that the
others sum to $O(H)$.

\paragraph{Multiplicities and labels.}
Every edge of a contributing quadruple occurs either twice or
four times. Halve all multiplicities to form a connected multigraph
$F$ with $n\le2N$ edge copies and excess $h=n+1-|V(F)|$.
The distinct edges span the vertices, so at most $h$ edges are
doubled in $F$. An edge doubled in $F$ has expectation
$\E t_e^4=m^2\rho$ in the product. Hence a quadruple contributes
at most $m^n\rho^h$.

In $F$ the root has degree two and all degrees are at most four.
Only $y,z$ can be leaves, since each visiting path at any other
nonroot vertex uses two incidences and each of its edges occurs
at least twice in the quadruple. Thus at most $2h$ vertices have
degree at least three, by summing degrees minus two.
Given $F$ marked at $j,y,z$, order any parallel copies and label
each edge copy by a pair of the four paths, splitting all four
labels between the copies of a doubled edge. A valid labelling
determines all four paths. At any unmarked vertex of degree two,
each visiting path must continue, so both incident copies have
the same pair of labels. By connectivity, labels at the marked
vertices and vertices of degree at least three determine the rest.
There are at most $6^{4(3+2h)}$ choices. For $h>0$, the contribution
per construction of the marked graph is therefore bounded by
\begin{equation}\label{mom:labels}
   C_0 m^n C^h,\qquad C_0=6^{12},\qquad C=6^8\rho=O(D/H).
\end{equation}
In particular the prefactor $C_0$ is independent of $\rho$.

\paragraph{Two arms and the remaining edges.}
The graph $F$ contains two simple paths, called arms, from $j$ to
$y$ and from $j$ to $z$ that use disjoint edge copies. To see this,
replace each undirected copy by a unit-capacity arc in each direction.
Add a sink with one incoming unit arc from each target, allowing
parallel arcs for coincident targets. Send half a unit along each
original path, splitting uses of doubled edges between copies.
This gives a fractional flow of value two. Starting at zero,
augmenting integral flow one unit at a time must also reach two,
since earlier failure would give a cut of capacity less than two
from the vertices reachable in the residual network. Cancel opposite
uses of the same copy and directed cycles. Decomposing the remaining
flow gives the two arms. They cover every bridge of $F$ because
an original path crossing a bridge must end on its far side.

Let $S$ be the set of explored vertices, initially the union of
the arms. Any unexplored edge copy incident to $S$ can start a
path back to $S$ with distinct interior vertices outside $S$.
Call such a path an \emph{ear}, allowing coincident endpoints.
If the first edge ends in $S$, take it alone. Otherwise it is
not a bridge, so there is a simple route back avoiding it. Stop
at the first hit of $S$. All copies on this route are unexplored
since every explored edge has both endpoints in $S$. Add this ear
to the explored graph and continue until every copy has been taken.
If the arms share $b$ vertices besides $j$, their union has excess
$b$. Each ear adds one more, so
\[
  h=b+\#\{\text{ears}\}.
\]
This identity assigns one factor $C$ in \eqref{mom:labels} to
each shared vertex other than $j$ and to each ear.

\paragraph{Summing over ears.}
Throughout the construction $|S|\le 2N+1$, and every ball of radius
eight contains at most $160$ vertices of $S$, since $S$ is covered
by the four original admissible paths. We retain these restrictions
in the count. For any given starting vertex in $S$,
\begin{equation}\label{mom:ear}
  \sum_{\text{ears}}m^\ell\le K/D,\qquad
  \sum_{\substack{\text{ears other than single edges}\\
                   \text{and two-step returns}}}m^\ell\le K/D^2 ,
\end{equation}
where $\ell$ is the ear length, $1\le\ell\le2N$, and $K$ is
independent of $d$. Indeed, for lengths up to seven there are at most
$160$ possible targets. The one-step probability to a given neighbor
and the probability of a two-step return are $1/D$. For any nonzero
displacement there are at most two ordered realizations in two steps.
Lengths three through seven give $O(D^{-2})$ by \eqref{mom:walk}.
For greater lengths the sum over lengths and targets is
$O(N^2D^{-4})=O(D^{-2})$. The conversion to $m^\ell$ costs a bounded
factor throughout.

Starting with any explored graph containing the arms, the sum of
$\prod_{\text{ears}} C m^\ell$ over completions can be bounded by
\begin{equation}\label{mom:completion}
  (1+CK/D)^{4(2N+1)}=O(1).
\end{equation}
To enumerate completions, scan the explored vertices in a queue,
starting in a fixed order and appending new vertices in order along
each ear. At each vertex allow four slots, each of which adds an ear
from that vertex or stays empty. Four suffice to exhaust all incident
copies, by the degree bound and the existence of an ear starting
with any remaining incident copy. Connectivity ensures that this
procedure can explore the whole graph. Pad the list with empty slots
to length $4(2N+1)$. The sum of possible next weights at each slot
is at most $1+CK/D$ by \eqref{mom:ear}. The list specifies all copies
in order of introduction, so parallel copies need no further ordering
factor. This proves \eqref{mom:completion} since $NC/D=O(1)$.
The same estimate applies after one or two initial ears have been
counted separately.

\paragraph{Intersecting arms.}
Fix two positive arm lengths of sum at most $2N$. Their weights
$m^\ell$ for total length $\ell$ are bounded by a constant times the
probabilities for two independent simple random walks from $j$.
Let $Z$ count positive times when the second walk hits a vertex
at a positive index of the first walk, and let $\theta$ be the first
such time, with $\theta=\infty$ if there is none. For valid arms $b\le Z$.
Without restrictions on the walks, symmetry and convolution give
\[
  \Prob(\theta<\infty)\le\sum_{i,k=1}^{2N}p_{i+k}(0)=O(D^{-1}).
\]
Indeed, the term $i+k=2$ is $1/D$, the terms with $3\le i+k<8$
sum to $O(D^{-2})$ and the others contribute $O(N^2D^{-4})$.

Let $E_1$ be the event that the first walk visits at most $160$
distinct vertices in every ball of radius eight. Fix such a first
walk. At each step of the second walk, given its history, at most
$160$ of the next $D$ choices can give a hit. Conditional on the
first hit and the history through it, the expected product of the
factors $C$ for subsequent hits is at most
$(1+(C-1)160/D)^{2N}=O(1)$ by iteration. Counting the first hit
once and then averaging over the first walk gives
\begin{equation}\label{mom:hit}
  \E[\mathbf{1}_{E_1}\mathbf{1}_{\{\theta<\infty\}}C^Z]
  \le C(1+(C-1)160/D)^{2N}\Prob(\theta<\infty)
  =O(1/H).
\end{equation}
This uses $C/D=O(1/H)$ even when $\rho$ diverges. Together with
\eqref{mom:completion} it bounds the contribution of all intersecting
arms for the given lengths.

\paragraph{Arms meeting only at the root.}
The arms now form a simple chain through $j$. Without ears the
paths to each target must coincide, and the two pairs share no edge.
Using their exact weights, the total for these terms over all lengths
is at most $(\E[R-1])^2$. With at least one ear, we estimate the
first ear before using \eqref{mom:completion}. There are three cases.

\begin{enumerate}[label=(\roman*)]
\item An ear other than a single edge or a two-step return has
total weight at most $(2N+1)CK/D^2=O(1/D)$ by \eqref{mom:ear},
including all choices of starting vertex.

\item A single edge that does not duplicate an arm edge joins
nonconsecutive adjacent vertices of the chain. Its weight summed
over choices is at most $2Cm$ times the number of such unordered
pairs. Averaged with the arm weights, the count is $O(N/D)$.
Indeed, read the first walk backwards to $j$, then the other
forwards. Before imposing restrictions on the arms, the concatenated
increments are independent uniform steps and adjacency depends
only on their partial sums. From each starting index, lag two
cannot give adjacency. The sum of adjacency probabilities for lags
$r=3,\ldots,7$ is $O(1/D)$ by $D\sup_z p_r(z)$, and longer lags
contribute $O(ND^{-3})$ by \eqref{mom:walk}. Summing over indices
gives the count, hence a cost $O(CmN/D)=O(1/D)$.

\item A duplicate of an arm edge or a two-step return creates a
doubled edge of $F$. All four original paths traverse it, so every
unmarked endpoint of this edge must have degree four in $F$.
For a two-step return the new middle vertex is unmarked and so far
has degree two. A duplicate of an arm edge cannot meet $j$, whose
degree is exhausted by the arms. Thus it has at least one unmarked
endpoint on the chain, now of explored degree three. In either case
choose one such vertex by a fixed rule. It has an unexplored incident
copy and we can take a second ear from it immediately. Only the
first starting vertex is freely chosen. By \eqref{mom:ear} the first
two ears together cost at most
$(2N+1)(CK/D)^2=O(1/H)$.
\end{enumerate}

For fixed lengths the total arm weight is bounded. Applying
\eqref{mom:completion} to the remaining ears in these cases, and
using \eqref{mom:labels} and \eqref{mom:hit}, we obtain $O(1/H)$
per length pair for all terms of positive excess. There are
$O(H^2)$ length pairs. Hence
$\E[(R-1)^2]\le(\E[R-1])^2+O(H)$, proving the variance bound.
\end{proof}

\subsection{Pairing the correlation row with the path sums}

\begin{proof}[Proof of Theorem~\ref{mom:theorem}]
For each admissible prefix $p$ of length at most $N$ ending at $v$,
let $T_p$ be the vector of Lemma~\ref{mom:variance} on $G_p$ rooted
at $v$. Use all continuations for which the full path is admissible
and of length at most $N$. The continuations themselves are admissible
and form a deterministic family. Extend the vector by zero outside
$G_p$ and put
\[
  R_p=\|T_p\|_2^2,\qquad F_p=\E[\Delta_p\cdot T_p].
\]
Decomposing by the first edge of the continuation gives
\[
  T_p=\mathbf e_v+\sum_{e:\,pe\text{ allowed}}t_eT_{pe}.
\]
Here $\mathbf e_v$ is the unit vector at $v$ and each $T_{pe}$
uses no coupling incident to $v$ in $G_p$.

Taking the inner product with $\Delta_p$, we can therefore average
over the sign of $K_e$ in each summand using
$\E_{\operatorname{sign}K_e}[t_e\Delta_p(y)]
=|t_e|\partial_e\Delta_p(y)$.
In \eqref{mom:sign} both fields have the required child law jointly
with $T_{pe}$ because this continuation depends only on residual
couplings. Thus
\[
  F_p=1+\sum_{e:\,pe\text{ allowed}}m
    \big(F_{pe}-\E_*[(1-b_{pe})\Delta_{pe}\cdot T_{pe}]\big).
\]
At the cutoff $F_p=1$. Write $\sum_p'$ for the sum over nonempty
admissible prefixes through the cutoff and $w_p=m^{|p|}$. Unrolling
the recursion gives one constant term for each prefix, of total
weight $\tau_x$. Cauchy--Schwarz, $1-b_p\le1-b_p^2$ and \eqref{mom:b}
give
\begin{align*}
  |F_{(x)}-\tau_x|
  &\le\sum_p' w_p \E_*[(1-b_p)\|\Delta_p\|_2\|T_p\|_2]\\
  &\le\Big(\sum_p' w_p L_p\Big)^{1/2}
      \Big(\sum_p' w_p\E[M_p^2R_p]\Big)^{1/2}.
\end{align*}
The first factor is at most $\sqrt W$ by \eqref{mom:loss}.
To handle dependence in the second, center $R_p$. By
Lemma~\ref{mom:variance} and $\E M_p^4\le u_p$,
\[
  \E[M_p^2R_p]\le u_p\E R_p+
     (\E M_p^4)^{1/2}(\Var R_p)^{1/2}
  \le Wu_p+O(\sqrt H)\sqrt{u_p}.
\]
Since $\sum_p' w_p\le W$, another application of Cauchy--Schwarz
and \eqref{mom:returns} gives
\begin{align*}
  \sum_p' w_p\E[M_p^2R_p]
  &\le W\sum_p' w_p u_p
    +O(\sqrt H)\Big(W\sum_p' w_p u_p\Big)^{1/2}\\
  &=O(H^2/D^2+H^{3/2}/D)
  =O(H^{3/2}/D).
\end{align*}
We conclude that $|F_{(x)}-\tau_x|=O(H^{5/4}/\sqrt D)$.

At the root, Lemma~\ref{mom:variance} gives $\E R_{(x)}=\tau_x$.
Expanding $\E\|\Delta_{(x)}-T_{(x)}\|_2^2\ge0$ now yields
\[
  X_x\ge2F_{(x)}-\tau_x\ge\tau_x-O(H^{5/4}/\sqrt D).
\]
This proves \eqref{mom:bulk} by \eqref{mom:mass}, since the mass
loss $O(H^2/D^2)$ is absorbed by this error. At distance $N$ we
can use cutoff $N-1$ throughout, losing just $Dm q^{N-1}\le Dm$
from the main term. The upper bound holds at all roots by
\eqref{mom:loss}.

For fixed $d,A$ the proportion of vertices at distance greater
than $N$ from $G^c$ tends to one as $L\to\infty$. The other rows
are nonnegative. Dividing the bulk estimate by $W$, the relative
error is $O(H^{1/4}/\sqrt D)=o(1)$ as $d\to\infty$, and
$q^N=(1-1/H)^N\to e^{-A}$. Thus
\[
  1-e^{-A}\le
  \liminf_{d\to\infty}\liminf_{L\to\infty}\frac{\chi}{W}
  \le\limsup_{d\to\infty}\limsup_{L\to\infty}\frac{\chi}{W}
  \le1 .
\]
Sending $A$ to infinity gives \eqref{mom:limit}.
\end{proof}
\section*{AI assistance}
AI tools contributed to proof development, literature searches, drafting and informal verification. Separate AI agents checked the arguments. These checks are preliminary and provide neither peer review nor formal verification.

\end{document}